\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.97in,headheight=15pt,headsep=18pt,footskip=32pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{10565C}
\title{The Asai normalization at the Guillera sextic}
\author{Christopher D. Long}
\date{30 December 2026}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Christopher D. Long},
 pdftitle={The Asai normalization at the Guillera sextic},
 pdfsubject={The invariant cohomology of a sextic fourfold and its tensor induction},
 pdfkeywords={Dwork pencil, Hodge classes, tensor induction, Galois representations}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\SO}{\mathrm{SO}}\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newtheorem{thm}{Theorem}
\title{The Asai normalization at the Guillera sextic}
\hypersetup{pdftitle={The Asai normalization at the Guillera sextic}}
\begin{document}\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The Asai normalization at the Guillera sextic\par}
\medskip Christopher D. Long\quad $\cdot$\quad 30 December 2026\par
\smallskip{\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}}
\end{center}
\begin{abstract}
In the version of Silaev's Theorem 1.4 cited below, the proposed Hodge--Tate pairs have unequal sums and the Asai twist has the wrong weight. We prove a corrected decomposition and verify the primitive cycle input by a two-circle intersection calculation. A calculation at five rational primes, with alternate primes when $\ell$ is among them, excludes the dihedral alternative without assuming that all open subgroups of a real quadratic Galois group correspond to totally real fields.
\end{abstract}
\section{Statement and scope}
Demb\'el\'e, Panchishkin, Voight and Zudilin \cite[Conjecture 5.1 and Tables 2.10, 5.2]{DPVZ} predict an Asai factor for row 12, with parameter $(3/5)^6$ and real quadratic discriminant $76$. Silaev \cite{Si} supplies the surface and proposes a Galois decomposition. We address the normalization and the irreducibility argument. The identification with the specific Hilbert modular form remains outside our result.

Consider the smooth sextic fourfold $X:\sum x_i^6=10\prod x_i$ in $\mathbf P^5_{\Q}$. Let $V_\ell$ be the invariants in primitive $H^4_{\rm et}$ under the diagonal sixth roots of unity of product one, modulo scalars. We use geometric Frobenius and index one for $\Q_\ell(-1)$. Work with algebraically closed local coefficients. We verify the nonzero class in $V(2)$ from \cite[Theorem 1.3]{Si} in Section~2. The invariant and primitive projectors are defined over $\Q$. We do not assume any computation of the determinant or any automorphy of a Hilbert eigenform.

\begin{thm}
Put $K=\Q(\sqrt{19})$. There is for each $\ell$ a geometric, totally odd representation $r$ of $\Gamma_K$ of dimension two, with labelled indices $\{0,3\},\{1,2\}$ in some order, and a finite character $\epsilon$ of $\Gamma_{\Q}$ such that
\[
 V_\ell\simeq\Q_\ell(-2)\oplus U_\ell,\qquad
 U_\ell(2)\simeq\operatorname{As}_{K/\Q}(r)(3)\otimes\epsilon .
\]
Here $\operatorname{As}$ denotes tensor induction. Either sign convention is absorbed by $\epsilon$. Both $r$ and $U_\ell$ remain absolutely irreducible after every finite extension of their ground fields.
\end{thm}

In \cite[Theorem 1.4 and \S8(d)--(i)]{Si} the pairs are $\{0,3\},\{0,1\}$ and the twist of the tensor induction in $U_\ell(2)$ is finite. A geometric determinant on a totally real field has parallel indices by the unit theorem. Moreover even the proposed tensor sums are $0,1,3,4$ before centering, whereas the target has $-2,-1,1,2$. A finite twist cannot change them. The error concerns the choice of scalar character. The two odd gaps are compatible with a geometric lift. This issue is distinct from the nonexistence of a lift over certain totally imaginary fields.

\newpage
\section{A short intersection proof for Silaev's cycle}
We use the parametrization and test tori of \cite[Theorem 1.3 and \S7]{Si}. Choosing the two omitted coordinates to be $0,1$ gives a calculation with two circles. On $X^\circ$ where all coordinates are nonzero, the map $u_i=x_i^6/\sum x_j^6$ is a finite \'etale cover of
\[
 Z^\circ=\{u\in(\Gm)^6:\ \sum u_i=1,\ \prod u_i=10^{-6}\}
\]
of degree $6^4$. Indeed choose sixth roots with product $1/10$ and divide by simultaneous sixth roots. Put $z=(t,t-1,t-s,s,s-1)$ where no entry vanishes, and $10u_i=\epsilon_i z^{m_i}$ with signs $+,+,+,+,-,-$ and exponent rows
\[
 \begin{pmatrix}
 -1&-1&2&-2&-2\\-1&-1&-2&2&2\\-1&0&2&-2&2\\
 -1&4&-2&2&-2\\0&-1&2&2&-2\\4&-1&-2&-2&2
 \end{pmatrix}.
\]
Column sums vanish and clearing denominators gives $\sum\epsilon_i z^{m_i}=10$. The last five rows have determinant $384$, so the monomial map on the five-torus is finite onto its translated image. The parameter domain embeds as a closed subvariety of that torus by the displayed linear equations for $z$. Thus the parameter map to $Z^\circ$ is proper onto its image and finite, with no missing boundary points there.

Take $|10u_j|=1$ for $2\le j\le5$, with $u_1$ the smaller root in modulus among $u_0,u_1$. This defines a smooth compact four-torus $T$. The sum of the two roots has modulus at least $0.6$ and their product has modulus $0.01$, so exactly one is inside $|u|=0.1$ by Rouch\'e. The last four exponent rows have rank four (first minor $96$) and kernel spanned by $(0,0,0,1,1)$. Taking real logarithms reduces the four equations to
\[
 |t|=|t-1|=|t-s|=1,\qquad |s|=|s-1|.
\]
Hence $t=1/2\pm i\sqrt3/2$ and $s=t\pm i$. The squared modulus $q=|s|^2$ is $2\pm\sqrt3$. Since $|10u_1|=q^2$, exactly one conjugate pair survives. The two circles in $t$ are transverse, as are the vertical bisector and the circle in $s$. The two signs agree since conjugation preserves orientation both on the complex parameter surface and on the four real logarithms. The intersection number of the parametrized cycle with $T$ is therefore $\pm2$.

Pull the pushed-forward cycle back along the cover and take its closure over $\Q$ in $X$. It is invariant and meets the full inverse image of $T$ with index $\pm2\cdot6^4$ by the projection formula. The hyperplane class restricts to zero on $X^\circ$. Thus the primitive component is nonzero. This argument requires no generic degree computation for the parameter map. For related intersection tests on different hypergeometric models see \cite{Art}.

\newpage
\section{The determinant without a Frobenius fit}
In the family $\sum x_i^6=6t\prod x_i$, the invariant primitive block has one line in each Hodge type $(4-j,j)$ for $0\le j\le4$. Indeed at zero the Griffiths residue basis \cite{Gr} in the Jacobian ring has monomial exponents from $0$ to $4$. Invariance forces all six exponents equal and the degree in type $(4-j,j)$ is $6j$. Use constancy in the smooth family. By primitive Hodge--Riemann the cycle line is nonisotropic, so its orthogonal complement $U_\ell(2)$ is defined over $\Q$ in the Galois sense. It is orthogonal of dimension four with indices $-2,-1,1,2$.

The determinant of the normalized rank-five block at $t$ is the quadratic character of $t^6-1$. Here is a computation including the arithmetic constant. At a sixth root of unity the singular points all have nonzero coordinates and, setting $x_0=1$, all other coordinates are sixth roots of unity with prescribed product. The diagonal group acts simply transitively. In logarithmic coordinates the Hessian there is $36I-6\mathbf1\mathbf1^t$ in five variables, and the parameter derivative is nonzero. These are ordinary double points. Their vanishing cycles are disjoint with nonzero self-intersection in even dimension, hence independent. Their span is a regular representation by simple transitivity. Picard--Lefschetz \cite[Expos\'e XV, \S3]{SGA} therefore gives determinant $-1$ on invariants at each of the six punctures (see also \cite{Katz} for the Dwork family). The geometric character agrees with the square root of $1-t^6$ since these loops generate the geometric fundamental group. The remaining constant is obtained at $t=0$.

At zero, the full diagonal group gives five lines indexed by the constant character vectors $k=1,\ldots,5$ modulo six. The pairs $(1,5),(2,4)$ pair perfectly after the twist. On each pair an isometry has determinant equal to the sign of its permutation of the two lines. The two signs coincide by cyclotomic action. The middle line is pulled back by $x_i\mapsto x_i^3$ from the primitive middle cohomology of $\sum y_i^2=0$. Indeed pullback is injective by degree, preserves primitivity by the hyperplane formula, and the primitive quadric line transforms by the determinant of the coordinate signs (interchange of the rulings). Its normalized character is that of $-1$ by the signed discriminant formula \cite[\S5.2]{Sai}. This proves the formula by Betti--\'etale comparison. At $t=5/3$,
\[
              5^6-3^6=28^2\cdot19.
\]
The cycle line after twist is trivial, so $W=U_\ell(2)$ has determinant the quadratic character cutting out $K$. All the cohomology used has good reduction outside $\{2,3,5,7,19\}$, by the smooth equation and comparison.

\newpage
\section{Projective factors and the scalar}
Over $\Gamma_K$ the group is contained in $\SO_4$. The tensor model is the quotient of $\mathrm{SL}_2\times\mathrm{SL}_2$ by the diagonal signs. Its projective image is $\PGL_2\times\PGL_2$. A determinant-negative isometry exchanges these matrix factors. In particular the two projective representations are conjugates by a lift of the nontrivial automorphism $\sigma$ of $K$. They are geometric: the adjoint representations are direct summands of the endomorphisms over $K$. Their nonnegative labelled gaps $m,n$ satisfy
\[
                  \{0,m,n,m+n\}=\{0,1,3,4\}
\]
by subtracting the minimum of the tensor weights. Thus they are $1,3$ and are interchanged at the other embedding. For $\GL_2\to\PGL_2$ the invariant in \cite[Proposition 5.5]{P} is the cocharacter class modulo the coroot lattice, namely the gap modulo two. Both gaps are odd, so that real-place criterion gives a geometric lift. Its determinant has a parallel odd index by the unit theorem. A single Tate twist makes that index $3$, giving the stated weights. No lifting theorem over an arbitrary totally imaginary field is used.

Choose the tensor identification by the exchange of the factors. The projectivizations of $W$ and $\operatorname{As}(r)$ then agree on the whole Galois group. For precision, choose the basis in the second space by the map from the first induced by a chosen $s\notin\Gamma_K$. Projectively $s$ then acts by swap with one return map given by the first factor at $s^2$. This is exactly the tensor induction formula, since the projective action of $\mathrm O_4$ lies in the semidirect product by swap. Thus their ratio is a character over $\Q$. After twisting the tensor induction by $3$ its weights match those of $W$. The ratio is geometric by the intertwining line in Hom, of weight zero, hence finite by class field theory.

At a real conjugation $d$ the trace on $W$ is zero by comparison, since conjugation exchanges distinct Hodge types. Both projective factors are nontrivial at $d$. Otherwise the other would have to be nonscalar and the tensor would have eigenvalues $1,1,-1,-1$ with opposite eigenspaces isotropic for the tensor pairing. Indeed a scalar factor times a nonscalar involution has tensor similitude $-1$, contradicting the isometry condition. Here the scalar adjustment is included in the first factor and the square of the tensor is one. Consequently $r$ is odd at both places.

The representation $r$ is irreducible. Two character constituents would both have parallel weights, giving equal gaps. Its projective image is infinite. The Zariski closure is reductive by irreducibility. If its identity component is proper, it is a torus and the image lies in its normalizer, with nontrivial quadratic quotient. This exceptional case cannot be dismissed by applying the totally real unit argument on arbitrary extensions.

\newpage
\section{A finite exclusion of the torus normalizer}
If the exceptional case occurs, its sign character $\chi$ is the action on the torus Lie line in the adjoint. It is unramified away from primes above $2,3,5,7,19$, also at good places above $\ell$ since finite crystalline characters are unramified. A Frobenius with sign $-1$ acts by an antidiagonal matrix on the two lines and has trace zero. At a split good rational prime with nonzero trace on $W$, therefore, $\chi$ is trivial on both Frobenius elements.

\lab{A trace test}
For $p$ good define
\[
 h_p=\sum_{0\le j\le(p-1)/6}
 \frac{(p-1)!}{j!^6(p-1-6j)!}(-10)^{p-1-6j}\pmod p.
\]
Then the trace on $V$ before twist is $h_p$ modulo $p$. Indeed average the fixed point counts for Frobenius composed with each diagonal $g=(g_i)$. Choose $a_i^{p-1}=g_i^{-1}$ and write $x_i=a_i y_i$. The fixed projective points correspond to rational projective $y$, and the transformed sextic $f$ has coefficients in $\mathbf F_p$ since $\prod g_i=1$. Count its affine cone by summing $1-f^{p-1}$. Modulo $p$ only the monomial $\prod y_i^{p-1}$ survives by total degree and the finite-field power sums. Its coefficient is unchanged since $\prod a_i^{p-1}=1$. Removing the vertex and dividing by $p-1$ gives $1+h_p$. The trace formula and weak Lefschetz subtract $1+p+\cdots+p^4$ for the ambient classes. Averaging gives precisely the primitive invariant trace. The cycle contributes $p^2$ before twist. We use this calculation only for $p\ne\ell$.

\lab{Square classes}
The Minkowski bound is $\sqrt{76}/2<5$ and primes above $2,3$ are principal by norms $-2,-3$. The class number is one. The primes above the five bad primes number seven since $2,19$ ramify, $3,5$ split and $7$ is inert. Hence the square classes of even valuation elsewhere have dimension at most nine by the unit theorem. For $u=\sqrt{19}$ take
\[
 -1,\quad170+39u,\quad13+3u,\quad4+u,\quad4-u,\quad9+2u,\quad9-2u,\quad7,\quad u .
\]
Their norms have the required support. In the table a one means nonsquare, in the displayed order. The rows have rank nine over $\mathbf F_2$, proving that these classes are a basis and that no nontrivial character survives. The script also checks full rank on deleting any one rational prime from a larger list. This avoids comparing traces at $\ell=p$ entirely.

\newpage
\section{Conclusion and reproducibility}
\begin{center}
\begin{tabular}{rrrc}
$p$&$u\bmod p$&$h_p$& quadratic tests\\\hline
17&6&1&\texttt{001100111}\\
17&11&1&\texttt{001011011}\\
31&9&17&\texttt{100111100}\\
31&22&17&\texttt{101111101}\\
59&14&25&\texttt{111101101}\\
59&45&25&\texttt{111011100}\\
61&18&7&\texttt{011000011}\\
61&43&7&\texttt{010000011}\\
73&26&19&\texttt{000110111}
\end{tabular}
\end{center}
Both projective factors therefore have full connected projective monodromy. The connected joint image surjects onto both $\PGL_2$ factors. By simplicity it is either the product or a graph. Every automorphism of $\PGL_2$ is inner. A graph would give equal projective gaps after finite restriction, impossible since restriction retains each label. The connected product acts irreducibly on the tensor via its simply connected cover. This proves the theorem and excludes Tate vectors in $U_\ell$ over every finite extension.

The analytic conclusion for the compatible system can also be separated from a modularity claim about $r$. The primitive invariant projector is defined by the diagonal average and the hyperplane class, and the cycle projector by the nonzero self-pairing. Good Frobenius polynomials are rational and independent of $\ell$ by the trace formula for powers with the same averaging. The system on $W$ is pure of weight zero, regular, irreducible, and orthogonal with trivial multiplier, hence totally odd in the polarized convention. The Hodge numbers and good reduction give the remaining weak compatibility conditions. Apply \cite[Corollary 2.2]{PT}, whose field convention includes $\Q$, for meromorphic continuation and the functional equation of the associated completed system. Undo the twist and restore the Tate factor. This argument does not identify any proposed bad Euler factors independently of the system.

\lab{Reproduction and scope}
Run \texttt{python3 -I Asai-checks.py}. It evaluates the multinomial coefficient two ways, checks the square classes, tests deletion of each residue characteristic and verifies the weight identities. It also checks the cycle identities and minors. No separate claim about period computations, modularity of $r$ over $K$ or priority is made. ChatGPT (OpenAI), including GPT-6 for the final audit, assisted with the proofs, literature search and computations and generated most of the text and code. This is a proposed proof, without formal or external verification.

\newpage
\section{What the calculation establishes}
The nonzero algebraic line belongs to the rank-five primitive invariant block. Its rationality follows directly from the pushforward and closure over $\Q$. The single Hodge number in bidegree $(2,2)$ then shows that the line accounts for every rational Hodge class in that block. No conclusion about the remaining primitive eigenspaces is needed. The finite character in Theorem~1 may depend on the lift and on $\ell$. Our conclusion about $L$-functions uses the system on the four-dimensional complement itself.

\begingroup\small\raggedright

\endgroup
\end{document}